\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{14,69,98}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Primitive quintic sums at 31 and 71 with even Z},pdfauthor={Xan Morice-Atkinson (submitter)},
  pdfsubject={Independent submission by Xan Morice-Atkinson. OpenAI's GPT models developed the proof and wrote the manuscript.}}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\pp}{\mathfrak p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\eqn}[1]{\textup{(\ref{#1})}}
\newcommand{\code}[1]{\texttt{#1}}
\title{\bfseries Primitive solutions of \(V^4+pY^2=Z^5\)\\ with even \(Z\) for \(p=31,71\)}
\author{\normalsize Submitted by Xan Morice-Atkinson}
\date{17 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Consider positive integer solutions of $V^4+pY^2=Z^5$
with $\gcd(V,pY)=1$ and $Z$ even for $p=31$ and $71$. The only possible
triples $(V,Y,Z)$ are $(1,1,2)$ and $(44059,1107503003,9810)$,
respectively. In each case a descent in a totally real quintic
field leaves one unit square class and an elliptic curve of rank
three. Comparing elliptic logarithms at all three places above
$p$ gives two equations on a single $p$-adic disk. These equations
determine the rational slope without a height bound or a
saturation computation. In response to prompts from the submitter,
OpenAI's GPT models developed the proof, wrote this paper and
formalized the classification in Lean.
This is an independent submission by Xan Morice-Atkinson. OpenAI has neither published nor endorsed this work.
\end{abstract}

\normalsize

\section{The two equations}

\begin{thm}\label{main}
Let $p\in\{31,71\}$ and let $V,Y,Z$ be positive integers with
$\gcd(V,pY)=1$ and $2\mid Z$. Then
\begin{equation}\label{eq}
               V^4+pY^2=Z^5
\end{equation}
holds precisely for the following values.
\[
\begin{array}{r r r r}
\toprule
p&V&Y&Z\\ \midrule
31&1&1&2\\
71&44059&1107503003&9810\\ \bottomrule
\end{array}
\]
\end{thm}

Both rows are verified by substitution. The problem is to prove
that there are no others. For $V=1$, Herrmann, J\'ar\'asi and
Peth\H{o} \cite[theorem and \S3]{hjp} determined the integral
solutions at both coefficients, including odd $Z$. In the positive
range they obtained the first row and proved nonexistence at 71.
Theorem~\ref{main} allows $V$ to vary and concerns only even $Z$.
Equivalently, among solutions in its scope with $V>1$, the second
row stands alone.

\paragraph{Related equations.}
Changing the sign of the fifth-power base gives the form
$x^5+y^4=-p z^2$. For the same signature, Bennett, Ellenberg and
Ng \cite[\S9]{ben} treat $V^4+2Y^2=Z^5$, and Jaswal
\cite[Theorem~1.1(a)--(c)]{jaswal} treats $x^5+y^4=Dz^2$ for
$D=2,3,-3$. The family $V^4+dY^2=Z^r$ has also been studied by
modular methods. For example, Pacetti and Villagra Torcomian
\cite[Theorem~7.3]{pvt} treat $d=7$ and primes $r>349$.
Golfieri Madriaga, Pacetti and Villagra Torcomian
\cite[Theorem~2.16]{gpvt} obtain an asymptotic result for prime
$d\equiv3\bmod8$ under a class number hypothesis. In the even
case of \eqn{eq}, primitivity forces $V,Y$ odd, so the coefficient
must be $7\bmod8$.

\paragraph{Strategy.}
The proof uses elliptic Chabauty in the spirit of \cite{bruin,flynn}.
The evenness of $Z$ singles out a factor above 2 in
$\Q(\sqrt{-p})$. Taking the trace of a fifth root gives a fixed
quintic field. Real signs and a square test above 2 leave one
elliptic curve over that field. A two-isogeny descent bounds its
rank by three. Three explicit points then span the space of global
logarithms in five local coordinates. A rational slope must satisfy
two equations in these coordinates. At 31 one extra residue survives
the first comparison, but the equations prescribe different next digits.
Appendix~\ref{data} gives the finite calculations and two ways to
check them.

\section{A fixed quintic field}

Write $s^2=-p$, $E=\Q(s)$ and choose $\Im(s)>0$. Define
\[
 \omega=(a+s)/2,\qquad \lambda=\omega/\bar\omega.
\]
The data below include the class number $j$ of $E$, the inverse
$k$ of $j$ modulo 5, and $c=\lceil j/5\rceil$.
\[
\begin{array}{r r r r r l}
\toprule
p&a&j&k&c&g(x)\\\midrule
31&1&3&2&1&x^5-20x^3+80x+60\\
71&21&7&3&2&x^5-80x^3+1280x-1480\\\bottomrule
\end{array}
\]
For example $j$ is obtained by counting reduced positive forms of
discriminant $-p$. For the leading coefficient $A$ one need only
try $3A^2\le p$ and $|B|\le A\le C=(B^2+p)/(4A)$ integral,
with $B\ge0$ on either boundary. The prime 2 splits in $E$.
Since $\Nm(\omega)=2^j$ and its trace is odd, $(\omega)=\pp^j$
for one prime $\pp$ above 2.

By \eqn{eq} both $V$ and $Y$ are odd. Orient
$f=V^2\pm Ys$ so that $\ord_{\pp}(f)=1$. Indeed $f,\bar f$
are divisible by 2, their sum has order one at each prime above 2 and their product is
$Z^5$. The two valuations at $\pp$ are therefore $1$ and
$5\ord_2(Z)-1$, and conjugation swaps them at $\bar\pp$.
Away from 2 their ideals are coprime, since a common prime
would divide $V$ and $pY$. Therefore $(f^j/\lambda)$ is a fifth
power of a fractional ideal. Indeed the two orders above 2 are
$0$ and $5j\ord_2(Z)$, and away from 2 the orders of $f$ are
multiples of five. The fifth root ideal is principal since
$5\nmid j$. The two units are fifth powers, so $f^j=\lambda y^5$
for some $y\in E$. Raising to $k$ and absorbing the excess powers
of $f$ now gives
\begin{equation}\label{orient}
 f=\lambda^k(A_1+sB_1)^5,\qquad
 Z=A_1^2+pB_1^2,\qquad A_1,B_1\in\Q .
\end{equation}
In particular $A_1$ is a $p$-adic unit and $B_1$ is $p$-integral.
Indeed $p\nmid Z$ and the two summands in the norm have distinct
valuation parities when both are nonzero. Thus the problem has a
single rational parameter
\[
 z=B_1/A_1\in\Q\cap\Z_p .
\]

Fix $\beta^5=\lambda$, and put
\[
 b=\beta^k(A_1+sB_1),\quad t=b+Z/b,\quad
 \xi=2^c(\beta+\beta^{-1}),\quad F=\Q(\xi).
\]
Since $\ord_{\pp}(\lambda)=j$, adjoining $\beta$ to $E$ has degree
five by ramification. Also $E(b)=E(\beta)$, and $b^5=f$.
Both $\beta$ and $b$ generate this degree-ten field over $\Q$ since
their fifth powers generate $E$. Their complex conjugates are
$\beta^{-1}$ and $Z/b$. Each is quadratic over its real trace field.
Consequently $\Q(t)=F$, the fixed field of complex conjugation.
Indeed each real trace generates a subfield of degree at least
five, and the fixed field has degree five. Every conjugate of
$\beta$ has modulus one, and every conjugate of $b$ has modulus
$\sqrt Z$. Thus all conjugates of both traces are real.

With $D_5(T,Q)=T^5-5QT^3+5Q^2T$, the identity
$D_5(u+v,uv)=u^5+v^5$ gives
\begin{equation}\label{trace}
 D_5(t,Z)=2V^2,\qquad
 g(\xi)=D_5(\xi,2^{2c})-2^{5c-j}(a^2-2^{j+1})=0 .
\end{equation}
The two monic equations have degree five and hence are minimal.
In particular $t$ is integral and $\Nm_{F/\Q}(t)=2V^2$.

\section{Isolating one unit class}

For the fields above the class number is one, the discriminant is
$2^4 5^5 p^2$, and 2 and 5 are both totally ramified. See
Appendix~\ref{data} for the certification and unit bases.

The valuation of $2t$ is even at every finite place. Away from
2 only primes over divisors of $V$ need attention. If $5\mid V$,
then $5\nmid Z$, and the Newton polygon of $D_5(T,Z)-2V^2$
has vertices $(0,2\ord_5(V)),(1,1),(5,0)$. Four roots would have
5-adic valuation $1/4$, impossible in a totally ramified quintic
extension. At any other odd prime dividing $t$, $Z$ is a unit
by primitivity. Factoring $t$ out of \eqn{trace} leaves a unit
with residue $5Z^2$, giving even order for $t$.

Over $\pp$, use $\ord_2(2)=1$. Then $\ord_2(b)=1/5$ and
$\ord_2(Z/b)\ge4/5$. Thus $2t$ has integral order 6 in the
completion of $F$. Since the class group is trivial, there are
a unit $u$ and $r\in F^\times$ with
\begin{equation}\label{sq}
                       2t=u r^2 .
\end{equation}
Choose $u$ among products of the first five columns of
Table~\ref{columns}, using each column at most once. Write the
index of such a product as the sum of $2^i$ over its chosen
columns $i$.

\paragraph{Real places.}
Write $\lambda=\exp(2\pi i\theta)$ with $0<\theta<1/2$. Over the
chosen embedding of $E$, label the roots
$\beta_i=\exp(2\pi i(i+\theta)/5)$, $0\le i\le4$. Increasing
order of $\xi$ corresponds to $i=2,3,1,4,0$ by comparison of
cosines. For some shift $\nu\bmod5$, the corresponding $b_i$ have
arguments $(\arg f+2\pi l_i)/5$ modulo $2\pi$, where
$l_i\equiv ki+\nu\bmod 5$ and $0\le l_i<5$.
Since $|\arg f|<\pi/2$, the trace $t_i$ is negative exactly at
$l_i=2,3$. Retain a unit if its signs agree for any shift.

\paragraph{The place above two.}
The completion of $F$ is $\Q_2(b)$ because $E_{\pp}=\Q_2$ and
$b$ has valuation $1/5$. Write $b=B_0 c_0$ with $B_0^5=2$
and $c_0\in\Z_2^\times$. Indeed $f/2$ is a unit and has a unique
fifth root in $\Z_2^\times$. Since $\ord_2(\bar f)\ge4$,
$c_0^5=f/2=V^2-\bar f/2\equiv1\bmod8$.
Thus $c_0\equiv1\bmod8$ is a square and $2b=B_0^6c_0$ is also
a square. The identity $2t=2b(1+Z/b^2)$ therefore gives the necessary condition
\begin{equation}\label{two}
           (1+d/\pi^2)/u\ \text{a local square},
      \qquad d\in\{0,2,4,6\},\quad d\equiv Z\bmod 8 ,
\end{equation}
where $\pi$ approximates $B_0$ as in Appendix~\ref{data}.
Indeed $\ord_2(\pi/B_0-1)>2$ follows from
$\ord_2(\pi^5/2-1)>2$ and residue field $\F_2$. The replacement
changes $1+Z/b^2$ by an element of valuation greater than two,
and both expressions are units, so their ratio is a square by Hensel.
The two tests give
\[
\begin{array}{r l c}
\toprule
p&\text{indices after the real test}&
 \text{surviving }(\text{index},d)\\\midrule
31&4,20,23,24,31&(24,2)\\
71&8,12,19,23,24,28&(23,2)\\\bottomrule
\end{array}
\]
The tests are necessary conditions only. In what follows take the
unique surviving representative $u$, which has norm one.
In particular every solution has $Z\equiv2\bmod8$.

\section{An elliptic curve and an upper bound for its rank}

Define
\[
 L=\beta^k+\beta^{-k},\quad M=s(\beta^k-\beta^{-k}),\quad
 A=2A_1,\quad B=2B_1,\quad T=LA+MB=2t .
\]
Here $L,M\in F$, $pL^2+M^2=4p$, and $T\ne0$. Put
$K_0=MA-pLB$, $Z_0=A^2+pB^2$ and $N=\Nm_{F/\Q}(r)$.
Expanding gives $pT^2+K_0^2=4pZ_0$, so
$H=4Z_0-T^2=K_0^2/p$. Taking norms in \eqn{sq} and
using \eqn{trace} gives
\[
 D_5(T,Z_0)=N^2,\qquad
 T^4-10T^2H+5H^2=16N^2/T .
\]
For the first equality both sides are $64V^2$. The second
follows by substituting $4Z_0=T^2+H$ into the first.
Consequently $q=K_0/T$ and $v=4pN/(rT^2)$ satisfy
$v^2=u(p^2-10pq^2+5q^4)$. With $D=pu$, set
\[
 E_\delta:\quad y^2=x(x^2+\delta Dx+5D^2),\qquad \delta=-10,5 .
\]
The point $(5u q^2,5u qv)$ belongs to $E_{-10}(F)$. Its
abscissa is
\begin{equation}\label{abscissa}
 x(z)=5u\left(\frac{M-pLz}{L+Mz}\right)^2 .
\end{equation}
It suffices to find every $z\in\Q\cap\Z_p$ for which this abscissa is possible.

\subsection{Two-isogeny descent}

For $y^2=x(x^2+ax+b)$ the isogenous model has
$a'=-2a$ and $b'=a^2-4b$. For $E_{-10}$ scaling the latter
coordinates by $1/4,1/8$ gives $E_5$, and from $E_5$ the
isogenous model is $E_{-10}$. Choose signs so that the isogenies are dual.
The class map to $F^\times/F^{\times2}$
sends the identity to $1$, $(0,0)$ to $b$, and other points to $x$.
Its kernel is the image of the incoming isogeny
\cite[\S2]{zywina}. The two quadratic factors have discriminants
$80D^2$ and $5D^2$. Since $[F:\Q]=5$, neither is a square, and
the nonzero rational 2-torsion point on either model has nontrivial
class 5. Thus the two class image sizes $h_{-10},h_5$ satisfy
\begin{equation}\label{rank}
 h_{-10}h_5=2^{2+\operatorname{rank}E_{-10}(F)} .
\end{equation}
Indeed the composition is multiplication by two, and the kernel of
the second isogeny contributes a factor two since its nontrivial
point is outside the first image.

The eight columns of Table~\ref{columns} suffice as square-class
generators for each image. Besides units they include generators
above 2, above 5 and at the unique unramified place over $p$.
The other two places above $p$ have ramification index two.
At any omitted place, write $v(D)=2h_0$ in integral normalization.
Divide $x,y,D$ by the uniformizer to powers $2h_0,3h_0,2h_0$.
Now $a$ is integral and $b$ is a unit. At nonzero valuation of
$x$, either $x^3$ or $bx$ has strictly lowest valuation and hence
$x$ has even order. Scaling has changed $x$ by a square. The same conclusion
holds for the torsion class.
Class number one now gives the assertion.

At a real place where $a<0$ one must have $x>0$ for a nonzero
abscissa. At a finite place, pair a candidate class with $b'$
and with selected nonzero local abscissas $x'$ on the isogenous
curve. Each quadratic Hilbert symbol must be $+1$.
For a direct proof suppose the candidate is represented by a
nonsquare abscissa $x$. Write
$xw^2=x^2+ax+b$ and $x'z'^2=x'^2-2ax'+b'$. Then
\[
 b'=(2x+a)^2-x(2w)^2,\qquad
 x'(z'^2-4x)=(2x+a-x')^2-x(2w)^2 .
\]
The second left-hand side has a nonzero norm factor $z'^2-4x$.
Both $b'$ and $x'$ are therefore norms from the quadratic extension
obtained by adjoining $\sqrt x$. For class $b$ use
$b'=a^2-4b$ and $x'z'^2=(x'-a)^2-4b$.
When $z'=0$ the latter identity already makes $b$ a local square.

Represent each constraint by a binary row whose $i$th bit is one
if the corresponding column fails the test. A candidate with
index $n$ passes if the common one-bits of $n$ and the row number
are even in count. The following independent rows are obtained by the
local tests of Appendix~\ref{data}.
\[
\begin{array}{r r l r}
\toprule
p&\delta&\text{rows in decimal}&\text{surviving classes}\\\midrule
31&-10&133,193,27,195,32,129&4\\
31&5&107,183,131,32,172&8\\
71&-10&163,241,217,227,32,124&4\\
71&5&219,243,163,32,126&8\\\bottomrule
\end{array}
\]
By \eqn{rank} the rank is at most three. A determinant of logarithms in the next
section gives the reverse inequality.

\section{Three local logarithms}

Take the following slopes and three points $P_0,P_1,P_2$ on $E_{-10}$.
\[
 z_*=-1\quad(p=31),\qquad z_*=-373/409\quad(p=71).
\]
These trial values are verified by substitution below. No assumption
about the completeness of the list enters their use.
The first point has abscissa $x(z_*)$. For the next two use
$x'+5D+5D^2/x'$ at the companion abscissas of Appendix~\ref{data}.
These formulas are verified in $F$ by checking that the right-hand
sides of the Weierstrass equations are squares. Fix one global
ordinate for each abscissa. Reversing a global choice negates a
whole row of logarithms and leaves its span unchanged.

\subsection{The local coordinates}

Let $K=\Q_p(s)$, with valuation normalized by $v(s)=1$, so
$\OK=\Z_p+\Z_p s$ and $v(p)=2$. Take the fifth root $\beta_0$
of $\lambda$ reducing to 1, and let $\zeta$ be the fifth root of
unity lifting the least nontrivial fifth root of unity modulo $p$.
These exist by Hensel since $p\equiv1\bmod5$. Evaluate $\xi$ at
$2^c(\beta_i+\beta_i^{-1})$ for $\beta_i=\beta_0\zeta^i$,
$i=0,1,2$. Conjugation over $\Q_p$ takes $\beta_0$ to
$\beta_0^{-1}$ and fixes $\zeta$. It pairs the indices $i,-i$
on the traces, so that these three embeddings give local degrees
$1,2,2$. They exhaust the places over $p$.

In each embedding put $N_i=M/s$, suppressing the embedding on
$L,M,u$. Thus $L^2-N_i^2=4$, $N_i$ is integral and $L$ is a
unit since a fifth root of unity cannot have square $-1$.
Divide the coordinates of $E_{-10}$ by $s^2,s^3$, respectively.
The new curve and prescribed abscissa are
\[
 Y_E^2=X(X^2+10uX+5u^2),\qquad
 X=5uU(z)^2,\qquad U(z)=\frac{N_i+sLz}{L+sN_i z}.
\]
The discriminant is a unit. Take the elliptic logarithm with
differential $dX/(2Y_E)$, divided by $s$, and denote it by
$\ell_i$. For a point $P$ take $n$ equal to the order of its
reduction and set $\ell_i(P)=\log_{\rm form}(nP)/(ns)$,
using the formal group parameter $-X/Y_E$
\cite[Chapters IV and VII]{silverman}. The reduction group
has even order because of $(0,0)$ and order strictly less than
$2p$ by Hasse, so $p\nmid n$. The formal logarithm converges
on the maximal ideal with values in that ideal, since its
degree-$j$ term there has valuation at least $j-2\ord_p(j)$.
Additivity shows that the normalized logarithm is a homomorphism
independent of the reduction-annihilating multiple.

Write $\ell_i=a_i+b_i s$ with coefficients in $\Z_p$. At $i=0$
the scaled image of a global point goes to its negative under
conjugation. Dividing the logarithm by $s$ gives $b_0=0$.
Use the coordinate order $(a_0,a_1,b_1,a_2,b_2)$.
Modulo $p^2$ the global logarithms are
\[
\begin{array}{r c rrrrr}
\toprule
p& &a_0&a_1&b_1&a_2&b_2\\\midrule
31&P_0&380&797&887&538&585\\
 &P_1&226&860&446&856&267\\
 &P_2&485&250&435&586&913\\\midrule
71&P_0&2842&1521&3786&4880&3615\\
 &P_1&1083&1499&4681&371&977\\
 &P_2&585&248&3094&40&4728\\\bottomrule
\end{array}
\]
Group the $a$ and $b$ columns into matrices $\mathcal A,\mathcal B$,
respectively. The first matrix has determinant $12$ modulo 31
and $53$ modulo 71. Thus the three points are independent and the
rank is exactly three. For every global point the grouped row
$(a,b)$ satisfies
\[
          b=aJ,\qquad J=\mathcal A^{-1}\mathcal B .
\]
Indeed some nonzero multiple lies in the subgroup generated by
the three points up to torsion. The relation holds after multiplication
by that integer and hence before multiplication in $\Q_p$.
It is integral since $\det\mathcal A$ is a unit. No saturation
assumption enters. In row order the matrices modulo $p^2$ are
\[
 J_{31}=\begin{pmatrix}356&507\\613&837\\932&668\end{pmatrix},
 \qquad J_{71}=\begin{pmatrix}3181&2502\\4680&4650\\4061&3002\end{pmatrix}.
\]

\subsection{A single power series on the whole disk}

Write $h=z-z_*$ and take $h\in\Z_p$. At each embedding choose
the analytic branch
\[
 Y_E=U(z)V_0(z),\qquad
 V_0(z)^2=5u\big(X(z)^2+10uX(z)+5u^2\big)
\]
agreeing with $P_0$ at $h=0$. Direct computation gives
$v(U(z_*))\le 1$ and a unit square on the right at $z_*$, as checked in the
local calculation below. The denominator $L+sN_i z$ is a unit for every $z\in\Z_p$.
Here $\OK[[sh]]$ denotes series in the variable $sh$ with
coefficients in $\OK$.
Over $\OK[[sh]]$ the square root with the specified constant
term exists recursively because twice that term is a unit.
This gives a single series converging throughout $\Z_p$.
At the simple place $U$ is anti-invariant and $V_0$ is invariant
by uniqueness. Thus the normalized logarithm still has $b_0=0$.

When $U=0$ the formula gives the point $(0,0)$, so even this
case is included. The point has constant reduction, and translation by $-P_0$
puts it in the formal group. More precisely the good reduction
model is a group scheme over $\OK$. In the variable $sh$ the
translated point has formal parameter with integral coefficients
and zero constant term. Substituting this parameter in the formal
logarithm gives one convergent power series on the disk, since
the degree-$j$ term of the logarithm loses at most $2\ord_p(j)$
digits in $s$. The resulting series plus the constant logarithm
of $P_0$, with normalization as before, has derivative
\[
 \frac{d\ell_i}{dh}=\frac{20u}{(L+sN_i z)^2 V_0(z)}
\]
by $U'=4s/(L+sN_i z)^2$ and the invariant differential.
Cancellation of $U$ in this formula extends across $U=0$.

The coefficient of $h^j$ in this derivative has valuation at
least $j$. The corresponding coefficient of $h^{j+1}$ has
valuation at least $j-2\ord_p(j+1)$. For $j\ge2$ this is at
least two and tends to infinity. Indeed if $e=\ord_p(j+1)>0$
then $j\ge31^e-1$. Thus modulo $p$ each of the five scalar
coordinates is quadratic. The same precision holds for divided
differences, since $(x^n-y^n)/(x-y)$ is integral for distinct
$x,y\in\Z_p$.

\subsection{Solving the simultaneous congruences}

Let $f_*(h)$ be the five-coordinate row on these branches.
Interpolation at $0,1,2$ gives
$f_*(h)\equiv f_*(0)+l h+q_2 h^2\pmod p$, with $f_*(0)$ the
row of $P_0$ and
\[
\begin{array}{r l l}
\toprule
p&l&q_2\\\midrule
31&(22,14,21,7,8)&(0,0,4,0,16)\\
71&(5,4,62,59,64)&(0,0,48,0,30)\\\bottomrule
\end{array}
\]
A global point gives a single value of $h$ in all three
embeddings because $z$ is rational. Only the ordinates may
differ from the chosen values at the prescribed abscissa. Simultaneous reversal of all
signs preserves the two equations. Keep the simple sign positive
and multiply the other coordinate pairs by $\epsilon_1,\epsilon_2$
independently. Group the resulting row into $(a,b)$ and write
$R(h)=b-aJ$. The $4p$ tests modulo $p$ give exactly
\[
\begin{array}{r r c c}
\toprule
p&h&(\epsilon_1,\epsilon_2)&R'(h)\\\midrule
31&0&(+,+)&(23,19)\\
31&3&(-,-)&(6,21)\\
71&0&(+,+)&(40,8)\\\bottomrule
\end{array}
\]
For the all-positive signs $R(0)=0$ exactly. For any nonzero $h$
divisible by $p$ the divided difference $R(h)/h$ reduces to the
nonzero derivative shown, so no such $h$ is possible.
In the remaining case at 31 a further evaluation gives
$R(3)\equiv(620,31)\pmod{31^2}$. A lift $h=3+31j$ would require
\[
 20+6j\equiv1+21j\equiv0\pmod {31},
\]
which is impossible since $20\cdot21-6\equiv11\pmod{31}$.
In both fields $z=z_*$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
The elements $\lambda^k$ are rational multiples of $97-15s$
and $2761495-374661s$, respectively. Direct expansion gives
\begin{align*}
 (97-15s)(1-s)^5&=2^{17}(1-s),\\
 (2761495-374661s)(409-373s)^5
   &=-2^{47}(44059^2+1107503003s).
\end{align*}
Equation \eqn{orient} fixes the pair $(V^2,Y)$ up to a common
positive rational factor by taking absolute coordinate ratios.
Each of the displayed pairs is primitive, as is $(V^2,Y)$.
The common factor is therefore one. The equation then determines
$Z$, giving the stated list.
\end{proof}

\appendix
\section{Computational certificates}\label{data}

\subsection{Field and descent data}

The following bases start with 1. In the remaining columns the
variable $x$ denotes $\xi$. For $p=31$ use
\[
 \left(1,\ \frac{x^3}{2}+x^2-6x-8,\ x,\
       \frac{x^4}{2}-8x^2+4x+16,\ x^2-8\right).
\]
For $p=71$ take $1$ followed by
\begin{align*}
 e_1&=(x^4-64x^2-20x+512)/84,\\
 e_2&=(x^3+4x^2-48x-128)/42,\\
 e_3&=(-x^3+3x^2+48x-96)/14,\qquad e_4=x-e_1 .
\end{align*}
\begin{table}[ht]
\centering
\begin{tabular}{c l r r}
\toprule
$i$&class&31&71\\\midrule
0&$-1$&$(-1,0,0,0,0)$&$(-1,0,0,0,0)$\\
1&unit&$(-1,0,-1,0,0)$&$(3,1,1,0,1)$\\
2&unit&$(3,3,-1,-1,-1)$&$(5,-1,0,-1,0)$\\
3&unit&$(11,-4,-1,-1,2)$&$(107,-19,-25,19,26)$\\
4&unit&$(-7,4,-4,2,-1)$&$(-39,-12,-8,1,-6)$\\
5&over 2&$(0,1,0,0,0)$&$(2,-1,0,-1,0)$\\
6&over $p$&$(13,7,5,2,1)$&$(-3,-1,1,1,0)$\\
7&over 5&$(15,10,6,3,1)$&$(-81,-24,-29,-2,-18)$\\\bottomrule
\end{tabular}
\caption{Square-class columns in the specified integral bases.}
\label{columns}
\end{table}

PARI \cite{pari} with \code{bnfinit} at flag one followed by
\code{bnfcertify} certifies class number one and the four
fundamental units. Real signs are checked by disjoint rational
isolating intervals for $g$ and Sturm counts for the unit polynomials.
In \eqn{two} take
$\pi=2x^4+x^3/2-24x^2+10x$ for 31 and
$\pi=x^2/2-16$ for 71. Check $\ord_2(\pi^5/2-1)>2$
in the normalization $\ord_2(2)=1$, and use
\code{nfislocalpower} for the
local test.

For the descent rows, start with the real conditions in increasing
order of $\xi$. Pair with $b'$ at primes above $p,5,2$ in that
order, inserting tests at $x'=iD$, $1\le i<5p$, immediately after
the test at the unramified prime over $p$. At two append the
following abscissas with $\varpi$ the column of index five.
Use the original isogenous model $(a',b')$ throughout.
\[
\begin{array}{rll}
\toprule p &\delta=-10&\delta=5\\ \midrule
31&4(1+\varpi+\varpi^3)&1+\varpi^2+\varpi^7\\
71&\varpi^2(1+\varpi^2+\varpi^4)&1+\varpi^7+\varpi^8\\\bottomrule
\end{array}
\]
Test an abscissa only if its right-hand side is a nonzero local
square. Take \code{nfhilbert} against the columns and discard
dependent rows. The factor 4 in the first entry converts the
$E_5$ abscissa to the original model, preserving the square class.
Only necessary local conditions enter the class counts.

For the two additional global points use the following companion
abscissas on $E_5$, in the same integral bases, divided by the
specified denominator. For $p=31$ the two numerator rows are
\[
\begin{array}{rrrrr}
135904&-96999&61132&-31279&11129\\
46759532&-33098142&20595191&-10813172&4068967
\end{array}
\]
with denominators $18,9$. For $p=71$ the first is
$(-288697,-85547,-104616,-7489,-64921)$ with denominator one.
The second has denominator $489338641$ and numerator
\begin{align*}
 (&7068108324731248,\ 2097132516302258,\ 2559402690521239,\\
  &180907734635796,\ 1587060852192419).
\end{align*}

\subsection{Precision and replay}
First compute in $F$. For $T_0=\xi/2^c$ put $S_1=1,S_2=T_0$ and
$S_{n+1}=T_0S_n-S_{n-1}$. Then $M=-paS_k/(2^j S_5)$ by the formula
for $\lambda-\lambda^{-1}$. Reduce this quotient modulo $g$ before
local evaluation, since $S_5$ vanishes modulo $s$ at both ramified
places. Equivalently, with $x=\xi$,
\[
 M=\begin{cases}
 (120+96x-15x^2-8x^3)/4 & (p=31),\\
 (32768-8880x-1024x^2+185x^3)/1344 & (p=71).
 \end{cases}
\]
Now compute in $(\Z/p^5\Z)[s]/(s^2+p)$ modulo $s^{10}$.
Lift $\beta_0$ and $\zeta$ by Newton iteration with unit derivatives.
The replay checks that the local and global evaluations of $L,M$ agree.

Scaling the global coordinates costs at most three digits in $s$.
For a point already in the formal group after scaling one can use
the original coordinates as Jacobian coordinates with last
coordinate $s$. Otherwise use affine repeated addition until the
first multiple reducing to infinity. For the final addition let
$(x_1,y_1),(x_2,y_2)$ be the summands and $r_0$ the reciprocal
slope. The parameter of their sum is
\[
 -X/Y_E=r_0\,
 \frac{1-r_0^2(10u+x_1+x_2)}
      {1-r_0^2(10u+2x_1+x_2)+r_0^3 y_1}.
\]
The denominator is a unit, including in the vertical case.
All intermediate slope denominators and the numerator used in taking
the final reciprocal are checked to be units.

For a formal parameter $\tau$ the invariant differential is
$(1+10u\tau^2+O(\tau^4))d\tau$, by expanding
$X=\tau^{-2}-10u+O(\tau^2)$. Terms of degree $j\ge5$ in the
logarithm have valuation at least $j-2\ord_p(j)\ge5$.
Thus use $\tau+10u\tau^3/3$ modulo $s^5$, then divide by $ns$
to obtain the two scalar coefficients modulo $p^2$.
For the slope samples, lift the square root with the residue of
the branch fixed at $P_0$. The three sample rows are
\[
\begin{array}{rr rrrrr}
\toprule p&h&a_0&a_1&b_1&a_2&b_2\\\midrule
31&1&557&98&416&421&919\\
&2&362&670&728&707&820\\
&3&849&405&149&1&474\\\midrule
71&1&291&1312&1695&1318&4561\\
&2&4911&4085&3392&2229&3224\\
&3&88&4870&2558&2998&527\\\bottomrule
\end{array}
\]

\subsection{A second check and reproducibility}

A separate calculation starts from the printed columns, checks the
unit lattice index, and tests unit squares at 2 by enumerating the
$2^5$ odd residues modulo $\varpi^6$. Their squares modulo
$\varpi^{11}$ suffice since $\ord_\varpi(2)=5$ and Hensel's
lemma applies at precision $11>2\cdot5$. It obtains the dyadic
Hilbert symbols by reciprocity from the real and odd places, using
the uniqueness of the place over 2. For a pair of integral elements
only odd primes dividing one of them can contribute.

For the global points this calculation uses the order of the
entire reduction group and PARI's elliptic multiplication.
For the varying point it expands the differential in $h$ through
degree three and integrates term by term. All omitted coefficients
of the integral vanish modulo $p^2$, since
$j-2\ord_p(j+1)\ge4$ for $j\ge4$. This recovers the sample rows
independently of addition at the samples. The sign of each global
ordinate is matched to the table by allowing one simultaneous
negation across its three embeddings. Both calculations use PARI
for number field arithmetic.

The Lean proof and both verification programs are available in the
\href{https://github.com/xangma/quintic-31-71}{GitHub repository}.
Zenodo archives version~1.0.0 of the software~\cite{quinticsoftware}.
The programs use Python 3.12 or later and
\code{cypari2} 2.2.4 with PARI 2.17.2. To run the two checks
from the root of the supplement, use
\begin{verbatim}
uv run scripts/check_quintic_tables.py
uv run scripts/verify_quintic_paper.py
\end{verbatim}
The first is the separate calculation just described. The second
follows the computations in the preceding sections of this appendix
and compares the slope coefficients, twist, global points and
logarithm data with the Lean source. The earlier sieve is available
in the research archive \cite{archive}.

The supplement contains a Lean~4 proof of Theorem~\ref{main}.
The command \code{lake build Quintic} checks
\code{Beal.Quintic.quintic\_classification}, an equivalence stated
entirely in natural number arithmetic. The proof uses Mathlib and
Stoll's library \cite{stolllean} for the Mordell--Weil theorem and
the full $2$-descent image formula. Lean verifies the number field
certificates without calling PARI. The command
\code{bash checks/verify.sh} also checks a separate statement using
the greatest common divisor and the remainder modulo two, then
replays its proof in an empty Lean kernel environment.

The formal proof needs only the upper bound three on the rank.
It constructs an additive logarithm on a subgroup containing the
three reference points and the candidate point. At each place it
compares the candidate directly with the first reference point,
choosing the sign of the ordinate locally. For a nonzero slope
increment $h$, the chord formula gives a parameter divisible by $h$.
The error estimate retains two digits after division by $h$. Two
vanishing minors then give the residue and lifting tests. This
proves the classification without formalizing the general analytic
continuation argument used above.

\paragraph{Acknowledgement.}
This work grew out of the Beal research archive \cite{archive}.

\paragraph{Attribution and verification.}
This is an independent submission by Xan Morice-Atkinson. OpenAI has neither published nor endorsed this work.
OpenAI's GPT models developed the mathematical argument and wrote
this paper. Xan Morice-Atkinson's role was limited to prompting the
models, asking follow-up questions and arranging the submission.
Astra, ChatGPT and Codex carried out the literature search,
computations and review. Codex formalized the proof in Lean and wrote
both verification programs. The programs use different methods but
share PARI for number field arithmetic. The Lean kernel checks the
formal proof without relying on either program's output.

\end{document}